\documentclass[11pt]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{thm}{Theorem}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\delta}
\title{Excluding an exceptional limiting axis for\\ parallel segment certificates}
\author{Atsuo Sadahiro}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For five parallel segments in three dimensions, bounded centers and nearly equal lengths impose restrictions on a unique optimal certificate of twelve signed triangles. We prove that the axis in the basis of the three rim centers cannot converge to $(1/2,1/2,0)$ in the normalization of Sadahiro's earlier classification. The earlier classification left eighteen candidate disks up to the stated symmetries. We exclude all of them as limits in this direction. We use a quadratic obstruction for one class of projected disks, a transfer of score bounds for another, and a comparison of supporting directions in the original Euclidean metric for the last class. A finite enumeration checks the signed triangle incidences used in the proof.
\end{abstract}

\section{The limiting axis}
For a unit vector $u$ and positive half-lengths $h_i$, consider the five segments $C_i=c_i+[-h_i,h_i]u$ in $\R^3$. Their margin is
\[
 M=\max\left\{0,\min_{\|v\|=1}\max_{1\le i\le5}
 \bigl(|v\cdot c_i|-h_i|v\cdot u|\bigr)\right\}.
\]
Set $C_{-i}=-C_i$. A face is a triple of signed labels of distinct absolute values, modulo simultaneous reversal. Its weight is the distance from zero to the convex hull of the union of the three signed segments. Call a family detecting if every signed pair modulo reversal occurs evenly and an odd number of faces have alternating signs in increasing absolute-label order. The maximum, over detecting families, of their least weight is $M$ by \cite[Theorem 1]{P3}. A family attaining it is an optimal certificate. We say that a face qualifies if its weight is at least $M$.

For parallel segments, equal lengths give a shortest optimal certificate of at most eight faces, while unequal lengths can require twelve \cite[Sections 18--22]{P3}. What can a sequence of unique twelve-face certificates look like as the lengths approach equality? We study the coordinates introduced in \cite[Sections 23--27]{P3}. After a common rescaling take $h_i\to1$. The convex hull of the signed centers projected along the axis is a polygon. When the polygon is a hexagon, we call the three labels giving its corners the rim labels. They provide a basis at the finite stages of the reduction below. Write $T$ for the map sending their chosen centers to $e_1,e_2,e_3$.

\begin{thm}\label{main}
Suppose the centers stay bounded, the half-lengths tend to one and at every stage $M>0$ with exactly one optimal certificate, consisting of twelve faces. In the generic rim normalization of \cite[Sections 23--24]{P3}, no subsequence satisfies
\[
                         Tu\longrightarrow(1/2,1/2,0)
\]
after any fixed signed permutation of the rim basis. Consequently, in the coordinates of \cite[Theorem 22]{P3}, one extra signed center must converge to $e_1$ along each normalized limiting subsequence.
\end{thm}

The conclusion concerns a normalized axis. Whether sequences satisfying these hypotheses exist at other limiting axes remains open here. The general lower bound of two endpoint contacts in the original frame \cite[Theorem 22]{P3} is unchanged.

\paragraph{What remains after the earlier classification.}
Theorem 22 of \cite{P3} left an exception to its vertex-copy statement. Even in that case, Theorems 23 and 24 of \cite{P3} already force a signed copy of $e_1$ or $e_2$ and allow us to exchange these coordinates. They give necessary incidence tests leaving eighteen representatives. The question here is whether any of those representatives can persist along a sequence with the specified axis limit. Sections 3--8 exclude them, including the cases where the required copy is present.

\paragraph{Background.}
The alternating-sign test is related to the parity of alternating simplices in Fan's lemma, as treated by Prescott and Su \cite{PS}. Topological bounds on the number of simplices under cup-product hypotheses \cite{AK} enter the general counting discussion in \cite[Theorem 2, Section 3]{P3}. Here the support size is fixed. The upper hull used below is the usual lifting construction for regular triangulations with height reversed (see \cite{K}). Its heights are constrained by the segment data, and optimality also depends on the Euclidean metric.

\section{Geometric and finite inputs}
\paragraph{General position.}
For a detecting support $Y$, let $b(Y)$ be its least face weight. Moving each center by at most $\varepsilon$ while keeping the lengths and direction fixed changes each signed segment by at most $\varepsilon$ in Hausdorff distance. Using the same convex coefficients before and after a move gives the same bound for every face hull and hence for its distance to zero. Taking a minimum or maximum over a fixed finite family preserves this Lipschitz bound. In particular it holds for $b(Y)$ and $M$.

At stage $n$ write $S_n$ for the unique optimizer and
\[
 \Gamma_n=M_n-\max_{Y\ne S_n} b(Y)>0
\]
where $Y$ ranges over other detecting supports. A displacement smaller than the stagewise bound $\min(1/n,M_n/2,\Gamma_n/3)$ keeps the margin positive and the optimizer unique, with a remaining gap greater than $\Gamma_n/3$. No uniform lower bound on $\Gamma_n$ is needed. The genericity conditions are the finite polynomial avoidance conditions of Section 18 of \cite{P3}. Subsequent refinements fix the support, the rim labels and the oriented disk.

We may also require that every three centers with distinct indices be linearly independent, by avoiding their determinant zero sets. The original limiting placements are preserved under these moves. All normalized limits in the theorem use the generic sequence itself. Inverting a degenerating rim basis need not preserve the size of a perturbation.

\paragraph{Reduction from the classification.}
Suppose the exceptional limit occurs. We use the following consequences of \cite[Sections 18, 23--27]{P3}, passing to a fixed choice of signs and labels along a subsequence. Suppress the sequence index and put
\[
 p_i=Tc_i,\quad p_{-i}=-p_i,\quad d=Tu,\quad G=MT,\quad
 \eta=\max_i h_i-\min_i h_i.
\]
If the common direction varies with the stage, an orthogonal change of frame at each stage makes it constant without changing $Tu$ or the normalized centers. Signs on individual labels and permutations preserve detection on cycles \cite[Section 23]{P3}. The signed points $p_i-h_{|i|}d$ give an upper hull in direction $d$. Its projection along $d$ is an embedded triangulated disk with rim order $1,-2,3,-1,2,-3$ up to reversal. Both signs of 4 and 5 are interior vertices. Each of the twelve upper triangles represents a distinct certificate face. In this paper an actual triangle always refers to its signs in the disk. The projected rim gives
\[
 c=d_3>0,\qquad d_1,d_2>0,\qquad |d_1-d_2|<c .
\]
By \cite[Theorems 21, 23 and 24]{P3}, after the allowed relabellings the limiting data satisfy
\[
 G\to (e_1-e_2)w^T/2,\quad \|w\|=1,\qquad
 p_4\to e_1,\quad p_5\to e_j,\quad j\in\{1,2,3\}.
\]
Call these types $(1,j)$. In this numbering 4 and 5 are the extra labels. A copy refers to a label with the same limiting signed point as a rim label. A full triangle has three distinct limiting vertices. The limiting lifted hull is the coordinate octahedron translated by $-(e_1+e_2)/2$.

\paragraph{Scores and the four-label obstruction.}
For a vector $V$ write $z=d\cdot V$ and set
\[
 S_i(V)=V\cdot p_i-h_{|i|}z,\qquad B(V)=\|G^TV\|.
\]
At $z\ge0$ and $V\ne0$, dividing $S_i$ by $\|T^TV\|$ gives the minimum product on the signed segment in the pulled-back unit direction. Since $M>0$, we have $\max_i S_i\ge B$ over signed labels, and an actual upper triangle attains the maximum at its outward normal. Four signed labels of distinct indices cannot all score at least $B$. Otherwise all four triples would have weight at least $M$. Their tetrahedral boundary has even edge counts and even alternating count, so taking symmetric difference with the optimizer would contradict uniqueness. At negative $z$ we use $S_i$ only as a linear continuation.

\paragraph{The finite input.}
Appendix A describes a reconstruction of the following counts. Row numbers refer to \texttt{open19.csv} of \cite{P3}, starting at one after the header.
\[
\begin{array}{c|c|r|r}
 \text{type}&\text{rows}&\text{oriented disks}&\text{representatives}\\\hline
 (1,3)&21\text{--}28&8&8\\
 (1,1)&1\text{--}8&8&4\\
 (1,2)&9\text{--}20&12&6
\end{array}
\]
We exclude the types in that order. Symbols for local normals and scalar coefficients are reused between cases.

\section{A copy of the third rim vertex}
Assume $p_5\to e_3$. Write $E=d_1-d_2$ and $\delta=c-E>0$.
Define the one-parameter family of normals and its threshold by
\[
 N(k)=(-1,1-(\dd+c(k-1))/d_2,k),\quad
 B(N)=\|G^TN\|,\qquad H(k)=1-B(N(k))^2 .
\]
Here $N(k)\cdot d=0$. The score of $-1$ is one for every $k$. Define
\[
 K=\|G^T(0,-c/d_2,1)^T\|^2,\qquad
 L(k)=N(k)\cdot p_5,\quad m=L'(k)\to1,\quad p=(1-L(1))/m .
\]
Thus $K>0$, $K\to0$ and $H$ has quadratic coefficient $-K$. In the projected triangle $(-1,2,3)$ write
\[
 -p_4=-\alpha e_1+\beta e_2+\gamma e_3+\tau d,\qquad
 \alpha+\beta+\gamma=1 .
\]
All three coefficients are positive, as justified below, and $\beta,\gamma\to0$.

\paragraph{Common discrete information.}
Rows 21--28 of \texttt{open19.csv} in the source of \cite{P3} contain the actual triangles
\[
 (-1,2,-4),\quad(-1,3,-4),\quad(2,3,-4),\quad (1,-2,3).
\]

The first three are exactly the star of the interior vertex $-4$. Its projected location gives the asserted convex combination. The opposite vertex $4$ is also upper. Comparing the lifted vertex with the same projected combination gives $\tau\ge -\eta$. Reflecting the signed centers and using the opposite upper vertex gives $\tau\le\eta$. Passing to the limit gives $\alpha\to1$. The missing triple $(-1,2,3)$ cannot qualify. Otherwise toggling the four triangles of $(-1,2,3,-4)$ would give a detecting family of size ten at the margin. 

Each disk also contains $(1,-3,-5)$ and an actual triangle containing both 1 and 4.

\subsection{Pinning the horizontal threshold}
\paragraph{The missing triple.}
Normalize the direction tying $-1,2,3$ to have first coordinate $-1$. The solution is
\[
 N_0=(-1,1+(h_2-h_1)z_0,1+(h_3-h_1)z_0),\quad
 z_0=\frac{\dd}{1-d_2(h_2-h_1)-c(h_3-h_1)}\sim\dd .
\]
A common signed score at least $B$ would qualify the missing triple. Hence
$B(N_0)>1-h_1 z_0=1-\dd+o(\dd)$.

\paragraph{The neighboring actual triangle.}
An upper normal $N_*$ for $(2,3,-4)$ approaches the direction $(-1,1,1)$ since its limiting triangle spans that octahedral facet. Set its first coordinate to $-1$ and write $z_*=N_*\cdot d$. The nonnegative deficit
$\Delta=S_{-4}(N_*)-S_{-1}(N_*)$ satisfies
\[
 \alpha\Delta\le 2(\max h_i-\min h_i)z_* .
\]
Indeed subtract the weighted rim scores from the maximum and use the representation of $-p_4$ and the bound on $\tau$. Thus $\Delta=o(z_*)$. The last two coordinates of $N_*$ are $1+(h_i-h_1)z_*+\Delta$ for $i=2,3$. Taking the product with $d$ yields $z_*\sim\dd$. Therefore $B(N_*)\le1-h_1z_*+\Delta=1-\dd+o(\dd)$. Both normals are within $o(\dd)$ of $R=(-1,1,1)$, and $B$ is uniformly Lipschitz. This proves
\[
 B(R)=1-\dd+o(\dd).
\]

Along the short segment from $R$ to $N(1)$ the derivative of $B$ in coordinate 2 tends uniformly to $1/2$, by the rank-one limit and the nonzero limiting value of $B$. The displacement is $-\dd/d_2$, so $B(N(1))=1-2\dd+o(\dd)$. Hence $H(1)=(4+o(1))\delta$.
\paragraph{A chord of the projected hexagon.}
Put
\[
 b_0=\beta/d_2,\qquad J=\gamma-b_0c .
\]
The projected rim order is $1,-2,3,-1,2,-3$ up to reversal by the mixed-edge rule of \cite[Section 24]{P3}. The actual triangle $(1,-2,3)$ cuts off the corner $-2$. The projected interior vertex $4$ lies strictly on the other side of the chord joining 1 and 3, by the disk property and general position. The functional
\[
 U=(1,-(d_1+c)/d_2,1)
\]
annihilates $d$ and has value one at 1 and 3, and value greater than one at $-2$ by $d_1+c>d_2$. Thus
\[
 1>U\cdot p_4=1-b_0\dd-2J,\qquad J>-b_0\dd/2 .
\]

If $p\le0$, at $k=1$ both labels 3 and 5 score at least one. Also $-1$ scores one and $-4$ scores $1-\beta\dd/d_2$. All four exceed $1-2\dd+o(\dd)$ eventually, a contradiction. Thus $p>0$, with $p\to0$.

At the other end let $q=\max(0,(1+L(-1))/m)\to0$ and $b=-1-q$. Labels $-3,-5$ score at least one. Label 2 scores $1+(c+E+cq)/d_2>1$, and label $-1$ scores one. Thus $H(b)<0$.

At $a=1+p$, labels $-1,3,5$ score at least one. Label $-4$ scores $1-b_0\delta+Jp\ge1-b_0\delta(1+p/2)$. Four-label exclusion gives $H(a)\le 2b_0\delta(1+p/2)=o(\delta)$ as a one-sided bound.
Exact interpolation of the quadratic gives
\[
 H(1)=\frac{1-b}{a-b}H(a)+\frac{a-1}{a-b}H(b)+Kp(2+q).
\]

Using $H(b)<0$ gives
\[
 (4+o(1))\dd\le o(\dd)+Kp(2+q),\qquad
 \dd\le(1/2+o(1))Kp .
\]
In particular $\dd=o(K)$. Interpolation at $-1$ gives the other upper bound
\[
 H(-1)=\frac{qH(a)+(2+p)H(b)}{2+p+q}+Kq(2+p)
 \le o(K).
\]
No lower estimate at $-1$ is needed.

\subsection{Comparing the two competing scores}
For a normal $V=(r,s,k)$ set $z=d\cdot V$. Continue the upper score formulas as linear forms even when discussing the plane $z=0$. Write
\[
 W=S_1-S_{-3}=r+k+(h_3-h_1)z,\qquad
 A=h_1-h_4-\tau-b_0+J(h_3-h_1).
\]
From $r+s=(z+\dd r-c(r+k))/d_2$ we obtain the exact identity
\[
 S_4-S_1=Az-b_0\dd r-JW. \tag{1}
\]

\paragraph{Upper bound for $A$.}
Use an upper normal for $(1,-3,-5)$, scaled so $r=1$. This is possible because $S_1\ge B>0$ and $z>0$. Its equality $W=0$ determines the line
\[
 V(z)=(1,(z-d_1-ck(z))/d_2,k(z)),\qquad k(z)=-1+(h_1-h_3)z .
\]
At zero this is $-N(1)$, and $S_{-5}-S_1=L(1)-1=-mp$. Along the line the derivative of this difference equals
\[
 -V'(z)\cdot p_5+h_1-h_5\longrightarrow0
\]
because $V'(z)\to(0,2,0)$ and $p_5\to e_3$. At the actual normal the difference vanishes, so its parameter $z_5>0$ satisfies $p/z_5\to0$. Label 4 cannot exceed label 1 there. Equation (1) gives
\[
 A\le b_0\dd/z_5=o(K).
\]
Here the factor $p$ in the improved interpolation estimate is essential.

\paragraph{Lower bound for $A$.}
At a positive upper tie of 1 and 4 we have $r>0$ and $0\le W\le 2r+2(h_3-h_1)z$ by comparison with both signs of 3. Consequently
\[
 Az=b_0\dd r+JW\ge b_0\dd(r-W/2)
 \ge-b_0\dd(h_3-h_1)z .
\]
It follows that $A=o(K)$ and $\max(0,-J)=o(K)$. In particular, for each fixed $r>s>0$, eventually $z>0$ and (1) implies
\[
 \begin{array}{ll}
 S_4\le S_1+o(K)&\text{if }|k|<r,\\
 S_4\ge S_1-o(K)&\text{if }k<-r .
 \end{array} \tag{2}
\]

\subsection{A quadratic forced to vanish}
Define the homogeneous quadratic $F(V)=(r-h_1z)^2-B(V)^2$. Let $\rho$ be the Euclidean norm of its six coefficients in the monomial basis. At $V=(0,-c/d_2,1)$ its value is $-K$. These vectors are bounded, hence $\rho>0$ and $K=O(\rho)$. Take a subsequential coefficient limit $F/\rho\to P$ of norm one.

\paragraph{The two signs of label 5.}
Fix $r>s>0$. We have $S_1,B\to(r-s)/2>0$.
If $|k|<r$, only labels 1 and 4 can meet the threshold for large indices, since every other signed limit point pairs strictly below $r$ with $V$. The margin formula and (2) give $S_1\ge B-o(K)$ and therefore $P(V)\ge0$.

If $k<-r$, both $-3$ and $-5$ strictly exceed the threshold in the limit. If $P(V)>0$, then $S_1-B$ is eventually at least a fixed positive multiple of $\rho$ by factoring $F$. By (2) label 4 also qualifies. This gives the forbidden four labels $1,4,-3,-5$. Thus $P(V)\le0$ for $k<-r$. Continuity forces $P(r,s,-r)=0$ for every $r>s>0$.

On the plane $r=s$, $P\le0$ since the forms $r-h_1z$ converge to $(r-s)/2$ and every point on that plane is a limit of points in their kernels, where $F\le0$. By continuity from $r>s>0$ we have equality for $r=s>0$, $|k|<r$. Each plane restriction thus vanishes on an open subset and is identically zero. Hence
\[
 P(r,s,k)=\lambda(r-s)(r+k),\qquad\lambda\ge0 .
\]

But $-N(-1)\to(1,-1,1)$ and $F(-N(-1))=H(-1)\le o(K)$ by the horizontal bound. Thus $4\lambda\le0$, contradicting unit norm. This excludes all eight disks.

\section{Two copies of the first rim vertex}
Suppose $p_5\to e_1$.
\paragraph{A bound passed through a projected triangle.}
In rows 1--8 of \texttt{open19.csv}, exchange 4 and 5 if necessary. The actual upper disk then has the triangle $(2,3,-4)$ and precisely the following triangles incident to $-5$:
\[
 (-1,2,-5),\qquad (-1,-4,-5),\qquad (2,-4,-5).
\]
Thus the projection along $d$ of $-5$ lies in the triangle with corners $-1,2,-4$. In fact the three incident triangles triangulate this region, since the vertex is interior and the projected disk is embedded. For any upper normal $N$,
\[
 S_{-5}(N)\ge \min\{S_{-1}(N),S_2(N),S_{-4}(N)\}.
\]
Indeed take the convex combination of the three lifted corners $p_i-h_{|i|}d$ with the same projection as the lifted vertex. Its height along $d$ cannot exceed that of the vertex on the upper hull. Pair with $N$ to obtain the inequality. No lower bound on the three weights is needed.

\paragraph{Starting at the opposite triangle.}
Take an outward unit normal $N$ of $(2,3,-4)$ and set $L=\max_i S_i(N)$, over signed labels. Then $S_2=S_3=S_{-4}=L\ge B(N)$. The limit is $N\to(-1,1,1)/\sqrt3$ since the limiting triangle spans that facet of the octahedron translated by the common limiting lift. In particular $z\to0$.

Write $\eta=\max_i h_i-\min_i h_i$. Express the projection of $-4$ as a convex combination of the six projected rim vertices. In space this gives
\[
 \sum_{i=\pm1,\pm2,\pm3}\lambda_i p_i=p_{-4}+\tau d,\qquad
 |\tau|\le\eta .
\]
The bound follows by comparing heights at $-4$ and at $4$ with the combination and its sign reversal, respectively. Both are upper vertices. Since $-e_1$ is extreme, $\lambda_{-1}\to1$. Consequently
\[
 0\le\lambda_{-1}(L-S_{-1})\le\sum_i\lambda_i(L-S_i)
 =\Big(\sum_i\lambda_i h_{|i|}-h_4-\tau\Big)z\le 2\eta z .
\]
The projected triangle bound now gives $L-S_{-5}\le4\eta z$ eventually, just as for $-1$.

Move to $N'=N-(z/2)e_2$. The path stays upper since $d_2\to1/2$. For $i\in I=\{-1,3,-4,-5\}$ the directional derivative of $S_i-B$ in direction $-e_2$ converges uniformly along this path to
\[
 -e_2\cdot(p_i^\infty-d^\infty+g)=1,
 \qquad g=(e_1-e_2)/2,\qquad d^\infty=(e_1+e_2)/2 .
\]
Indeed $G\to gw^T$ and the limiting normal pairs strictly negatively with $g$, so $\nabla B\to-g$ along the shrinking path. All four limiting signed points have second coordinate zero. Taking the derivative at least $1/2$ gives
\[
 S_i(N')-B(N')\ge (1/4-4\eta)z>0
\]
for all sufficiently large indices. The direction may lose label 2, which is absent from $I$. This is the reason for first transferring the bound to $-5$ at $N$.

This contradicts the four-label obstruction and excludes type $(1,1)$.

\section{Copies of the first and second rim vertices}
Assume henceforth $p_5\to e_2$. We first locate the smaller of two positive gaps
\[
 \delta_+=d_2+c-d_1,\qquad\delta_-=d_1+c-d_2 .
\]
Write $m=\min(\delta_+,\delta_-)$ and $D=\max(\delta_+,\delta_-)$. Then $m+D=2c$.
\paragraph{Projection into a diamond.}
The actual triangle $(1,2,-3)$ cuts off the vertex $-3$ of the projected hexagon. Its interior contains no projected disk vertices. The opposite triangle contains no extra vertices either, since both signs of each extra label occur. General position excludes points on the chords. The remaining diamond has corners $\pm1,\pm2$. Thus for $i=1,2$, $j=3-i$, write
\[
 p_{i+3}=(1-u_i)e_i+v_i e_j+\tau_i d,\qquad
 |1-u_i|+|v_i|<1,\qquad |\tau_i|\le\eta .
\]
Indeed a convex combination of the four corners has precisely the displayed first two coefficients before the axial shift. Comparing the two opposite upper vertices with the two reflected combinations gives the height bound as in Section 4. Hence $u_i,v_i\to0$ and $U_i=u_i+v_i>0$.

\paragraph{Two full triangles.}
The following are actual triangles in the two mixed facets in the limit. A plus column uses the limiting normal $(-1,1,1)$ and a minus column uses $(1,-1,1)$.
\[
\begin{array}{c|cc}
 \text{P3 representative}& + & -\\\hline
 9,10,12 &(3,-4,5)&(1,3,-5)\\
 11,13 &(2,3,-4)&(1,3,-5)\\
 14 &(2,3,-4)&(3,4,-5)
\end{array}
\]

The partner rows $18,20,17,19,16,15$ correspond respectively to $9,10,11,12,13,14$. Exchange 1 with 2 and 4 with 5 and interchange the columns.
For each of these two triangles take its actual upper normal $N_\pm$, scaled to maximum score one, and put $z_\pm=N_\pm\cdot d>0$. The normals converge to the listed vectors because the limiting lifted triangles span supporting planes with support value one. In particular $B(N_\pm)\le1$.

At either normal write $z=N_\pm\cdot d$. The three corresponding signed rim labels have scores $1-O(\eta z)$. For label 3 this is exact equality. For a signed rim label $\sigma i$ replaced by a copy, take the convex combination in the diamond, with signs chosen for the copy. Its weight on $\sigma i$ tends to one, since the limit is an extreme point. The weighted sum of the nonnegative deficits is at most $2\eta z$ by the height comparison of Section 4. Thus the deficit is at most $(2+o(1))\eta z$. In particular, at $N_+$ the coordinates are
\[
 (-1-h_1z+O(\eta z),\,1+h_2z+O(\eta z),\,1+h_3z).
\]
Taking the dot product with $d$ gives $z_+\sim\delta_+$, since $-h_1d_1+h_2d_2+h_3c\to0$. Interchanging 1 and 2 gives $z_-\sim\delta_-$. These estimates are relative even for the smaller gap.

\paragraph{Whenever a copy occurs.}
Suppose $\sigma(i+3)$ is in the full triangle, with corresponding rim signs $\sigma i,-\sigma j$. Let $D_i,D_j$ be the two rim deficits there. Pair the diamond representation with the normal and subtract the half-length term. Since the copy has score one,
\[
 U_i=\big((1-u_i)h_i-v_i h_j+\sigma\tau_i-h_{i+3}\big)z
      -(1-u_i)D_i+v_iD_j .
\]
The coefficient of $z$ is at most $2\eta-U_i h_i+v_i(h_i-h_j)$, and $v_iD_j=o(\eta z)$. Consequently
\[
 U_i\le (2+o(1))\eta z .
\]

The plus face contains $-4$ and the minus face contains $-5$ in each orientation. Thus $U_1\le(2+o(1))\eta\delta_+$ and $U_2\le(2+o(1))\eta\delta_-$. If a face uses both copies, both bounds hold with its own gap.

\paragraph{A horizontal combination.}
Use the opposite of the minus normal to form
\[
 t=\frac{z_-}{z_++z_-},\qquad
 N=tN_+-(1-t)N_-,\qquad Z_0=\frac{2z_+z_-}{z_++z_-}.
\]
Then $N\cdot d=0$, $B(N)\le1$ by convexity and evenness, and $N$ is nonzero since its first coordinate tends to $-1$. The signed rim products $X=-N_1$ and $Y=N_2$ satisfy
\[
 X=1+h_1 Z_0-O(\eta Z_0),\qquad Y=1+h_2 Z_0-O(\eta Z_0).
\]
Indeed $tz_+=(1-t)z_-=Z_0/2$. The two height contributions add after reversing both the normal and the rim signs. In particular both labels exceed one. The horizontal scores of $-4,5$ equal
\[
 (1-u_1)X-v_1Y=1+(1+o(1))Z_0-U_1,\qquad
 (1-u_2)Y-v_2X=1+(1+o(1))Z_0-U_2.
\]
If both were at least one, four labels would qualify. Thus
\[
 (1-o(1))Z_0\le\max(U_1,U_2)\le(2+o(1))\eta D .
\]
By monotonicity and homogeneity of the harmonic mean, $z_\pm\sim\delta_\pm$ gives $Z_0\sim 2mD /(m+D)$ even for unbalanced gaps. Hence $m/(m+D)\le(1+o(1))\eta$. Thus $m=o(D)$ and $Z_0\sim2m$. The smaller side cannot contain both copies, since then both losses would be $O(\eta m)$. Pass to a subsequence fixing the smaller side. After the simultaneous exchange if needed take $m=\delta_+$ and $D=\delta_-$. The eight remaining rows are
\[
                 11,\ 13,\ 14,\ 16,\ 17,\ 18,\ 19,\ 20 .
\]

All contain $(2,3,-4)$, $(1,-2,-5)$ and $(1,2,-3)$. Since $U_1=O(\eta m)$, the horizontal bound requires $U_2\ge(2-o(1))m$.

\section{A direction with three controlled scores}
\paragraph{The common tie.}
From now on use $X=S_1$ and $Y=S_{-2}$ as linear forms. Thus for $V=(r,s_2,k)$ and $z=d\cdot V$, $X(V)=r-h_1z$ and $Y(V)=-s_2-h_2z$. We test qualification only when $z>0$ in what follows. The diamond formulas give
\[
 S_4=(1-u_1)X-v_1Y+b_1z,\qquad
 S_{-5}=(1-u_2)Y-v_2X+b_2z ,
\]
where
\[
 b_1=(1-u_1)h_1-v_1h_2+\tau_1-h_4,\quad
 b_2=(1-u_2)h_2-v_2h_1-\tau_2-h_5.
\]
Let $C^\star$ be the upper normal of $(1,-2,-5)$ at maximum score one, $Z=d\cdot C^\star$. Since $X=Y=S_{-5}=1$, we have $b_2 Z=U_2$. As in Section 5, $0<b_2\le(2+o(1))\eta$. Hence $m=o(Z)$. Also
\[
 [1-d_1h_1+d_2h_2]Z=d_1-d_2+c C^\star_3,\qquad C^\star_3\le1+h_3 Z,
\]
so $Z\le(1+o(1))D$ and $C^\star$ stays bounded.

\paragraph{A lower bound for $b_1$.}
At an upper normal for 4 of maximum score one, $X,Y\le1$ and $Y\ge-1-2h_2z$. If $v_1\le0$, then $b_1z\ge U_1$. If $v_1>0$, then $b_1z\ge u_1-v_1-2v_1h_2z$. Since $|v_1|<u_1$, in both cases $b_1\ge-O(U_1)$.

\paragraph{The three normals.}
Write $N=N_+$, $F=N_-$, $p=d\cdot N\sim m$ and $H=d\cdot F\sim D$. In particular $Z/H\le1+o(1)$.
Take the upper normal $W$ of $(1,2,-3)$ scaled to first coordinate one, possible since label 1 has positive score. With $z_W=d\cdot W$,
\[
 W=(1,1+(h_2-h_1)z_W,-1-(h_3-h_1)z_W),\qquad
 z_W=\frac{d_1+d_2-c}{1-d_2(h_2-h_1)+c(h_3-h_1)} .
\]

Thus $W\to(1,1,-1)$, $z_W\to1$ and $s=X(W)\ge B(W)>0$.
The gap bounds give $m=O(U_2)$ and $p=o(Z)$. For $D_1=1-X(F)$, either 1 occurs in the minus face or 4 does. In the latter case $b_1Z\le U_1$ at $C^\star$ and
\[
 (1-u_1)D_1=b_1H-U_1+v_1(1-Y(F))\le U_1H/Z+O(U_1).
\]
Hence $(Z/H)D_1=O(U_1)$ in both groups. In fact $1-Y(F)=O(\eta H)$ by the rim deficit estimate and $v_1\le U_1$ even when $v_1$ is negative. Multiplying the displayed inequality by $Z/H$ only uses an upper bound on that ratio.

\paragraph{Tilting the normal.}
Set $\lambda=Z/(2H)$ and $\alpha=1-\lambda$, so $\alpha\ge1/3$ eventually. Define
\[
 V=-\alpha N+\lambda F,\qquad E=V-U_2 W.
\]
Since $p=o(Z)$ and $U_2=b_2 Z=o(Z)$, we have $d\cdot E=Z/2+o(Z)>0$. Write $L_5=S_{-5}-X$. At $-N$, the rim deficits give $X=1+2h_1p-O(\eta p)$ and $Y-X=O(\eta p)$. The identity
\[
 L_5=(1-u_2)(Y-X)-U_2X+b_2z
\]
therefore gives $L_5(-N)=-U_2+o(U_2)$. Here $m=O(U_2)$ and $b_2p=o(U_2)$. Since $\lambda D_1=O(U_1)=o(m)$, $L_5(F)=D_1$ and $L_5(W)\to-2$,
\[
 X(V)=1+(2+o(1))\alpha m,\qquad
 L_5(E)=(2-\alpha+o(1))U_2>0 .
\]
Furthermore
\[
 (1-u_2)(Y-X)(E)=L_5(E)+U_2X(E)-b_2(d\cdot E)
 =(5/2-\alpha+o(1))U_2>0 .
\]
The remaining score satisfies
\[
 S_4(E)-X(E)=-U_1 X(E)-v_1(Y-X)(E)+b_1(d\cdot E)\ge-O(U_1),
\]
using $v_1\le U_1$ and the lower bound for $b_1$. The other two scores $Y(E)$ and $S_{-5}(E)$ strictly exceed $X(E)$. Thus if $X(E)\ge B(E)$, four-label exclusion forces $S_4(E)<B(E)$. In either case $(X(E)-B(E))_+=O(U_1)=o(m)$, where the subscript denotes the positive part.

\paragraph{A supporting vector.}
Define
\[
 A=-G^TN,\quad B_f=G^TF,\quad w_0=G^TW,\quad e=G^TE/B(E),
 \qquad a=1-e\cdot A,\quad f=1-e\cdot B_f .
\]
Since $\|A\|,\|B_f\|\le1$, both $a,f$ are nonnegative. At $E$ we have
\[
 B(E)=e\cdot G^TE=1-\alpha a-\lambda f-U_2 e\cdot w_0 .
\]
Subtracting this from $X(E)=X(V)-U_2s$ gives
\[
 (2+o(1))\alpha m+\alpha a+\lambda f
 \le U_2(s-e\cdot w_0).
\]
We have absorbed the $o(m)$ term using $\alpha\ge1/3$. Define
\[
 L_*=\frac{m+a}{Z}+\frac{f}{H},\qquad K_*=\|G^T(F+N)\|^2.
\]
Division by $Z$ uses $\lambda f/Z=f/(2H)$ exactly. Thus for a fixed constant $C_0$,
\[
 0<L_*\le C_0 b_2(s-e\cdot w_0)\le 2C_0 b_2s . \tag{3}
\]
Since $\|e-A\|^2\le2a$ and $\|e-B_f\|^2\le2f$, we have $K_*=\|B_f-A\|^2\le4(a+f)=O(DL_*)$ using $Z,H=O(D)$.

\section{The sign of the inner product}
We show that $s-e\cdot w_0$ in (3) can be bounded by the slack $g_0=s-B(W)$ and an error that can be absorbed.
\paragraph{The opposite full face.}
In each row take the actual triangle with limits $e_1,e_2,e_3$. Its labels are
\[
\begin{array}{c|c}
 11,14,17,20 &(3,4,5)\\
 16,19 &(2,3,4)\\
 13,18 &(1,3,5).
\end{array}
\]
Scale its normal $P$ to $d\cdot P=z_W$. Then $P\to(1,1,1)$. Indeed any limiting unit normal supports the translated octahedron on the face containing all three vertices, and the limiting axial product is positive. Write $s_P$ for its maximum score, and $\Delta=P-W$. For $i\in\{1,2\}$ and $j=3-i$, a copy $i+3$ in this triangle satisfies
\[
 u_i P_i-v_i P_j\le(\tau_i+h_i-h_{i+3})z_W\le2\eta z_W ,
\]
by comparison with its rim label. If $v_i\le0$ this gives $u_i=O(\eta)$. Otherwise $u_i\le U_i=O(\eta D)$ by Section 5. In either case $|v_i|<u_i$.

Let $a_i=s_P-S_i(P)$ for $i=1,2$. If the rim label itself occurs then $a_i=0$. Otherwise the copy cannot exceed that rim label at $W$, where both rim labels attain $s$. Since the axial products agree,
\[
 0\le a_i\le u_i|\Delta_i|+|v_i||\Delta_j| .
\]
The same upper bound holds for $s-S_{i+3}(W)$ in this latter case.

Since $\Delta_i=s_P-s-a_i$ for $i=1,2$, the two increments differ by at most $O(\eta)\max_{i=1,2}|\Delta_i|$. Together with $d\cdot\Delta=0$, $\Delta_3\to2$, this gives
\[
 \Delta_1,\Delta_2=-(1+o(1))D,\qquad s_P=s-(1+o(1))D ,
\]
where $D\sim2c$. Indeed the weighted average of the increments is $-c\Delta_3/(d_1+d_2)$. Hence $s\ge(1-o(1))D$. Every listed triangle uses at least one copy. At $W$ this copy must score strictly below $B(W)$, since $1,2,-3$ already qualify. Thus
\[
                  0\le g_0=O(\eta D).
\]

\paragraph{A transverse distance.}
Let $v=c_3-(u\cdot c_3)u$, so $\|v\|=R>0$ since $Tc_3=e_3$ and $Tu=d$ are independent. The pullback gives
\[
 \langle G^T(F+N),v\rangle
 =M\big[F_3+N_3-(u\cdot c_3)(H+p)\big].
\]

The bracket tends to two since the centers are bounded and $F_3,N_3\to1$. Thus $M^2/R^2=O(K_*)=O(DL_*)$. For a bounded normal $Q$, the two products
\[
 u\cdot G^TQ=M(d\cdot Q),\qquad
 (v/R)\cdot G^TQ=(M/R)(Q_3-(u\cdot c_3)d\cdot Q)
\]
are $O(M/R)$ since $R$ is bounded.
Orthogonal projection onto the plane spanned by $u$ and $v/R$ sends $A,w_0$ to vectors of length $O(\sqrt{DL_*})$. The same holds for $e$ since $\|e-A\|^2\le2a=O(DL_*)$. The component of the unit vector $e$ on the perpendicular line has magnitude tending to one. Subtract a bounded multiple of $e$ matching the component of $w_0$ on that line. The residual is $O(\sqrt{DL_*})$. This proves
\[
 0\le\|w_0\|^2-(e\cdot w_0)^2=O(DL_*),\qquad
 \|w_0\|-|e\cdot w_0|=O(DL_*/s).
\]
Indeed $\|w_0\|=s-g_0\sim s$ because $g_0=O(\eta D)$ and $s\ge(1-o(1))D$. Factoring the difference of squares therefore costs at most a constant times $1/s$. In particular $DL_*/s=O(Db_2)=o(D)$.

\paragraph{A direct sign test.}
Here $e\cdot G^T(F+N)=a-f=O(DL_*)=o(D)$, and $Ge\to(e_1-e_2)/2$ by $\|e-A\|\to0$. The mixed rim estimates of Section 5 give $F_1+N_1=h_1(H-p)+O(\eta(H+p))$ and $F_2+N_2=-h_2(H-p)+O(\eta(H+p))$. Inserting $F+N=(D+o(D),-D+o(D),2+o(1))$ gives $(Ge)_3=-D/2+o(D)$. The first two terms of $(Ge)\cdot\Delta$ cancel to order $o(D)$ since $\Delta_1,\Delta_2=-D+o(D)$ and $(Ge)_1+(Ge)_2=o(1)$. Thus $\Delta_3\to2$ gives $e\cdot G^T(P-W)=-D+o(D)$. If $e\cdot w_0\le0$ on a subsequence, then $e\cdot w_0=-s+o(D)$ since $g_0=O(\eta D)$. Consequently
\[
 e\cdot G^TP=-s-D+o(D)<-s_P ,
\]
contrary to $B(P)\le s_P$. We conclude
\[
 L_*\le C_0 b_2 g_0+C_1 b_2(D/s)L_*,\qquad L_*=O(b_2 g_0)
\]
by (3), because $C_1 b_2D/s\to0$ and the last term can be absorbed.

\section{The final comparison}
The proof will follow from the single estimate
\[
                      |v_1|=O(U_1/U_2). \tag{4}
\]
If $v_1\ge0$, then $v_1\le U_1$, so assume $v_1<0$. For rows 11, 14, 16, 17, 19 and 20, label 4 occurs at $P$. At this normal $Y-X\to-2$ and
\[
 0\le S_4-X=-U_1X-v_1(Y-X)+b_1z_W.
\]
Since $S_4(C^\star)\le1$ gives $b_1\le U_1/Z$, we get $|v_1|=O(U_1/Z)$, which implies (4) by $U_2=b_2 Z$.

Row 13 contains $(1,2,4)$. Take its normal $P'$ scaled to $d\cdot P'=z_W$. Every limiting unit normal supports the limiting lifted hull at the first two vertices and is proportional to $(1,1,k)$ for $|k|\le1$. Its axial product stays positive. Hence $P'$ is bounded and its first two coordinates tend to one. Again $Y-X\to-2$ and $S_4=X$, so the preceding bound applies.
\paragraph{A supporting line in the projection.}
Project along $d$ in the basis of the first two rim vertices by
\[
 \pi(x,y,k)=(x-d_1k/c,\ y-d_2k/c).
\]
This map is defined at every finite stage since $c>0$. The only actual triangles incident to 4 in row 18 are
\[
 (1,3,4),\qquad(1,4,-5),\qquad(3,4,-5).
\]
Thus the projected vertex 4 is interior to the triangle of $1,3,-5$. Indeed its three incident triangles surround it in the embedded projected disk and their outer edges form the three sides. The projected points are
\[
 \pi(p_4)=(1-u_1,v_1),\quad \pi(p_1)=(1,0),\quad
 \pi(p_3)=(-d_1/c,-d_2/c),\quad \pi(p_{-5})=(-v_2,u_2-1).
\]
For the affine function $f(x,y)=1-x+y$, the values of $f(x,y)+U_2y$ at the three corners in that order are
\[
             0,\qquad (D-d_2U_2)/c,\qquad u_2 U_2 .
\]
The last two are strictly positive eventually since $U_2/D=O(\eta)\to0$ and $u_2>0$. Moreover the last two corners have negative second coordinate. Convexity therefore gives
\[
             v_1<0,\qquad 0<-v_1 U_2<U_1 .
\]
No uniform bound on the barycentric weights or on $1/c$ was used.

This proves (4) in row 18 as well.

\paragraph{Conclusion.}
At $W$ the three labels $1,2,-3$ already qualify, so $S_4(W)<B(W)$. Since $b_1\ge-O(U_1)$, equation (4) gives
\[
 0\le g_0<s-S_4(W)\le O(U_1+|v_1|)=O(U_1/U_2).
\]
Consequently
\[
 0<m/Z\le L_*=O(b_2U_1/U_2)=O(U_1/Z)=O(\eta m/Z).
\]
Both $m$ and $Z$ are strictly positive at each finite stage. Cancelling $m/Z$ therefore gives $1\le C\eta$ for a fixed $C$, contradicting $\eta\to0$ even if $m/Z\to0$. This finishes the exclusion of type $(1,2)$. The vertex-copy assertion now follows from \cite[Theorem 22]{P3}, completing the proof of Theorem~\ref{main}.\hfill$\square$

\appendix
\section{Reproducing the signed incidences}
We take from \cite{P3} the reduction to three carrier types, the mixed rim, the full-facet overlap obstruction and the vertex-copy derivative test. The enumeration starts from all $\binom53 2^3=80$ signed triples. Here a carrier is the signed limiting rim vertex of a label.

\paragraph{Candidate faces.}
Map positive indices to $1,2,3,1,j$ respectively and extend by sign. Enumerate all triples of distinct indices with all signs. Reject opposite carriers, simultaneous carriers $-1,-2$, and the following situation: a negative first or second carrier occurs, neither positive first nor positive second carrier occurs, and some copy lacks its signed rim label. These are the cofaciality, upward and derivative tests in Section 27 of \cite{P3}. Retain at most one triangle for each full limiting facet and at most one from each pair of opposite triangles.

\paragraph{Completion.}
Prescribe degree one at the six actual mixed rim edges. All other used edges, including chords between rim vertices, have degree two. Choose an unfinished rim edge or an interior edge currently used once. Branch over its possible incident triangles, rejecting already closed edges. Stop a branch if the number of unfinished edges exceeds three times the remaining face count. This is necessary since every such edge requires another incident face. An actual disk cannot be missed if the frontier closes early: every unchosen component would have to be separated from the chosen faces in the face adjacency graph. That graph is connected for a triangulated disk, as is seen by joining interior points by a path avoiding vertices.

At twelve faces require degree at least three at each signed extra vertex, odd alternating count and binary boundary rank eleven modulo reversal. Indeed the support itself is a cycle. Another independent cycle would either detect directly or yield another detecting cycle by addition. The output here consists of candidates satisfying necessary tests. No embedding is inferred from edge counts.
\[
\begin{array}{c|r|r|r|r}
 j&\text{initial signed faces}&\text{search nodes}&\text{retained}&
 \text{representatives}\\\hline
 1&39&1037&8&4\\
 2&44&1459&12&6\\
 3&43&1620&8&8
\end{array}
\]

For type $(1,1)$ exchange 4 and 5. For type $(1,2)$ simultaneously exchange 1 with 2 and 4 with 5. Keep all orientations in type $(1,3)$. The supplied \texttt{verify.py} generates the sets before reading the reference tables, checks their equality with the data of \cite{P3} and tests the face incidences used in Sections 3--8. These are finite checks of necessary conditions. The analytic exclusions use the actual projected disk.

\end{document}